\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{amsart}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} % provide euro and other symbols
\else % if luatex or xetex
  \usepackage{unicode-math} % this also loads fontspec
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\input{glyphtounicode}
\pdfglyphtounicode{Delta}{2206}
\pdfglyphtounicode{Omega}{2126}
\pdfglyphtounicode{Theta}{0398}
\pdfglyphtounicode{circleplusdisplay}{2A01 FE02}
\pdfglyphtounicode{dotaccent}{02D9}
\pdfglyphtounicode{logicalandtext}{22C0 FE01}
\pdfglyphtounicode{macron}{00AF}
\pdfglyphtounicode{mapsto}{21A6}
\pdfglyphtounicode{parenleftBig}{0028 FE02}
\pdfglyphtounicode{parenleftBigg}{0028 FE04}
\pdfglyphtounicode{parenleftbig}{0028 FE01}
\pdfglyphtounicode{parenleftbigg}{0028 FE03}
\pdfglyphtounicode{parenrightBig}{0029 FE02}
\pdfglyphtounicode{parenrightBigg}{0029 FE04}
\pdfglyphtounicode{parenrightbig}{0029 FE01}
\pdfglyphtounicode{parenrightbigg}{0029 FE03}
\pdfglyphtounicode{producttext}{220F FE01}
\pdfglyphtounicode{radicalBig}{221A FE02}
\pdfglyphtounicode{radicalbig}{221A FE01}
\pdfglyphtounicode{summationdisplay}{2211 FE02}
\pdfglyphtounicode{summationtext}{2211 FE01}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\ifPDFTeX\else
\fi
\usepackage{xcolor}
\usepackage{longtable,booktabs,array}
\usepackage{calc} % for calculating minipage widths
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  % disable illegal ligatures
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\hypersetup{
  pdftitle={A certified local obstruction to a Paranjape Prym realization of a selected Mumford fourfold},
  pdfauthor={Yin Haining},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title[Local Prym obstruction]{A certified local obstruction to a Paranjape Prym realization of
a selected Mumford fourfold}
\author{Yin Haining}
\thanks{ORCID: \href{https://orcid.org/0009-0002-0767-5417}{0009-0002-0767-5417}.}
\date{4 January 2027}

\begin{document}
\maketitle

\textbf{Preprint, version 1 (4 January 2027).}

\subsection{Abstract}\label{abstract}

The deformation from six-line double-plane K3 surfaces carrying
Paranjape's algebraic Kuga--Satake correspondence to K3 surfaces
associated with Mumford fourfolds is a proposed route to exceptional
Hodge classes. We give a certified obstruction to one specific
realization of this route. Our quaternion algebra is over the cyclic
cubic field of conductor 7 and ramifies at two primes over 13. At a
particular CM point we construct a six-line model by an exact theta
inverse, select its associated cyclic degree-four genus-five curve by a
square-class calculation, and forget the cyclic-four symmetry while
retaining the ramified double cover of an elliptic curve. In explicit
holomorphic coordinates we calculate the two equations defining the
tangent image of the full ramified Prym map. The Mumford direction has
two nonzero blocks; the determinant of their contractions with these
equations is certified nonzero for both half-spin assignments. The
certificate uses outward integer interval arithmetic rather than
rational relations guessed from approximate periods. We also establish ordinary central isogeny and deduce countability in
any one smooth one-parameter cover family and a punctured exclusion for bounded-degree
polarized isogenies in the marked local chart. The conclusion is
local to the selected smooth double cover and does not preclude other
realizations of the exceptional Hodge classes.

\subsection{1. Statement and prior
context}\label{statement-and-prior-context}

Let \(F=\mathbf Q(\theta)\), with \(f(T)=T^3+T^2-2T-1\) and \(\theta\)
the positive root in \((1.24,1.25)\). Put \[
\delta=13-20\theta+16\theta^2,\qquad D=(-\delta,13\theta)_F.
\] Here \(\delta\) denotes the field element, not only its value at the
selected embedding. The quaternion generators satisfy
\(i_D^2=-\delta,\ j_D^2=13\theta,\ i_Dj_D=-j_Di_D\). Let \(\mathcal A\)
be the weight-one Mumford variation associated with \(D\), at the
compact CM torus \(\operatorname{Res}_{F/\mathbf Q}F(\sqrt{-\delta})^1\)
with the positive embedding active. We use a marked local uniformizing
parameter at that point, with nonzero Kodaira--Spencer direction.

Sections 2--3 specify an exact six-line K3 and a smooth ramified double
cover \(C_2\to E'\), \(g(C_2)=5,\ g(E')=1\), with eight branch points
and Prym polarization type \((1,1,1,2)\).

\textbf{Theorem.} For the selected CM datum and the curve \(C_2\to E'\)
specified below, there is no smooth local deformation of this particular
double cover along the indicated nonconstant Mumford germ whose Prym
weight-one rational Hodge variation is relatively isogenous to
\(\mathcal A\). This includes deformations forgetting the central
cyclic-four automorphism and finite ramified base change. Here a
relative Hodge isogeny means a flat rational identification of the local
systems inducing fibrewise isogenies; we allow polarization similitudes,
not only polarization-preserving isomorphisms.

The proof consists of exact algebraic identities, standard period
theory, and a finite certified interval calculation (Lemma 5.2). No
rational or integral central isogeny matrix is inferred from approximate
periods.

The \emph{concept} of deforming Paranjape's six-line construction is
prior. Bouchet--Hanselman--Pieper--Schiavone {[}BHPS, §5.2{]} explicitly
propose it for their genus-four Jacobian families corresponding to
triangle groups \(\Delta(2,3,7)\) and \(\Delta(2,3,9)\). Their
quaternion algebra has no finite ramification and at their specified
\(t=0\) degeneration the elliptic base becomes rational. Our datum is
finite-ramified, with two primes over 13, and the chosen elliptic centre
is smooth. Our theorem does not decide their two particular
degenerations. Marcucci--Naranjo {[}MN{]}, Naranjo--Ortega {[}NO{]}, and
related work supply the general infinitesimal Prym theory; the
contribution here is its application to a specified period using a
certified determinant.

The arithmetic choice is also placed in context: Zheng [Zhe, Example 3.1]
already gives the type of conductor-seven Mumford datum with two finite
places over 13 that defeats the Gaussian and Eisenstein embedding
hypotheses. We do not claim this arithmetic strategy as new. The specified
CM marking, smooth cover, and certified obstruction in the full
double-cover Prym deformation space are the subject of this article.

\subsection{2. Exact arithmetic and six-line
period}\label{exact-arithmetic-and-six-line-period}

\subsubsection{2.1. The CM adjoint space}\label{the-cm-adjoint-space}

Write \(a_0=1+4\theta^2\), \(\sigma(\theta)=\theta^2-2\). Thus
\(\delta=a_0\sigma(a_0)\) is totally positive,
\(\operatorname{Nm}(a_0)=181\) and \(\operatorname{Nm}(\delta)=181^2\).
The roots of \(f\) mod 13 are \(7,8,10\), with \(\delta\) residues
\(7,6,9\); \(-\delta\) is nonsquare at the first two and square at the
third. The entry \(13\theta\) has valuation one at each. At primes over
181 (roots \(37,43,100\)), \(13\theta\) has nonzero square residues
\(119,16,33\). At other odd primes both entries are units. The two
negative real embeddings are ramified, the positive one split. Prime 2
is inert, so its unique place is split by reciprocity after these four
ramified places. Thus the rational corestriction of \(D\) has trivial
Brauer class.

On the pure-quaternion adjoint space take
\(q(v)=2\operatorname{Tr}_{F/\mathbf Q}(v^2)\), where \(v^2\) is scalar.
The Tate space at the CM point is \(Fi_D\), of Gram matrix \(-2M\),
where \[
M=\begin{pmatrix}139&-177&353\\-177&353&-568\\353&-568&1097\end{pmatrix}
=P^tP,\quad
P=\begin{pmatrix}-11&18&-31\\-3&-5&6\\-3&-2&-10\end{pmatrix}.
\] It is rationally \(\langle-2\rangle^3\). Its orthogonal complement
\(T_6=Fj_D\oplus Fi_Dj_D\) has Gram blocks in the powers basis \[
B=\begin{pmatrix}-26&130&-104\\130&-104&338\\-104&338&-416\end{pmatrix},
\quad C=\begin{pmatrix}-4602&9178&-14768\\9178&-14768&28522\\-14768&28522&-48880\end{pmatrix}.
\] For an explicit basis change use the following triples and integers,
writing \(\beta=(e,v)\) and \(\lambda\) for the rescaling factor:

\begin{center}\begin{tabular}{@{}llllrrr@{}}
\toprule
Block & e & v & z & $\beta$ & k & $\lambda$ \\
\midrule

B & (2,−2,−3) & (0,1,0) & (−31,10,15) & −546 & 21 & 40 \\
C & (−20,25,24) & (1,0,0) & (−507,317,355) & −32942 & 1267 & 820 \\
\bottomrule
\end{tabular}\end{center}

In each block \(q(e)=(z,e)=(z,v)=0\), \(q(z)=-26k^2\), and
\(q(v)=-104,-4602\) respectively. Set \[
e_0=e/\lambda,\quad f_0=\lambda(v-q(v)e/(2\beta))/\beta,\quad z_0=z/k .
\] Each block becomes \(U\oplus\langle-26\rangle\); the two negative
summands change to \(\langle-2\rangle^2\) using columns
\((2,3)/13,(-3,2)/13\). Therefore
\(T_6\simeq U^2\oplus\langle-2\rangle^2\) rationally.

The three conjugates of \(a_0\) generate distinct primes over 181.
Modulo 2 their associated valuations of the three conjugates of
\(-\delta\) are cyclic rotations of \((1,1,0)\). A square relation must
use none or all three; their product is \(-181^2\), not a square in
totally real \(F\). The Kummer rank is therefore three. The eight spin
weights of the Mumford representation are distinct and form a single
rational Galois orbit. The Galois conjugates of the active Hodge
cocharacter span the three torus coordinates; the six nonzero adjoint
roots likewise form a single orbit. Thus the rank-six CM Hodge structure
is simple, with \(h^{2,0}=1\).

The Hodge line is represented in the two powers-basis blocks by \[
(p,\mathrm i p/\sqrt{\delta(\theta)}),\qquad
p=(\theta^2+\theta-2,1+\theta,1)/f'(\theta).
\] The other root vectors are obtained by using the other real roots of
\(f\) and either sign of \(\mathrm i\). These are exact, rationally
marked adjoint period data.

\subsubsection{2.2. Marking and inverse theta
constants}\label{marking-and-inverse-theta-constants}

We use Matsumoto--Terasoma {[}MT, Proposition 2, Eq. (11), Eq. (19),
Table 1, Propositions 5--7{]}. Let \((A,B_0,Z)\) be the \(B\)-block
coordinates of \(p\) in the above \((e_0,f_0,z_0)\) basis, obtained as
\((p,f_0),(p,e_0),-(p,z_0)/26\); similarly let \((C_0,D_0,W)\) be its
\(C\)-block coordinates. Put \(r=\sqrt{\delta(\theta)}\) and \[
w=(A,2Z+3\mathrm i W/r,\mathrm i C_0/r,-\mathrm i D_0/(2r),-3Z+2\mathrm i W/r,-B_0/2).
\] Using indices from zero, set \(\omega=-(w_5,w_1,w_3,w_2,w_4,w_0)\)
and \[
\tau=\frac1{\omega_5}\begin{pmatrix}
\omega_2&-(\omega_1-\mathrm i\omega_4)/(1+\mathrm i)\\
-(\omega_1+\mathrm i\omega_4)/(1-\mathrm i)&-\omega_3
\end{pmatrix}.
\] The Hermitian imaginary part \((\tau-\bar\tau^t)/(2\mathrm i)\) is
strictly greater than \(0.2I\). Approximate values, \textbf{not inputs},
are \[
\tau\approx\begin{pmatrix}.8352393384\mathrm i&-1.1162442569-.2232488514\mathrm i\\
.7714982375-.1542996475\mathrm i&1.6785611169\mathrm i\end{pmatrix}.
\]

The rational marking can be checked without recognizing a numerical
period. For a general vector of \(T_6\), write its coordinates in the two
hyperbolic-plus-negative bases as \((A,B,Z,C,D,W)\). Its quadratic form is
\[
 q=2AB+2CD-26Z^2-26W^2.
\]
Put \(v=(A,2Z+3W,C,-D/2,-3Z+2W,-B/2)^t\). Let \(H\) be the symmetric
matrix whose only nonzero entries are
\(H_{05}=H_{50}=H_{23}=H_{32}=H_{11}=H_{44}=-1\) (indices from zero),
and put \(\omega=Hv\). Then \(H^2=I\) and direct substitution gives
\[
 q=2v^tHv=2\omega^tH\omega.
\]
This is the rational quadratic marking to the \(2H\) intersection form of
[MT, Proposition 2]; it does not assert an integral lattice isomorphism.
Substituting \((C,D,W)=\mathrm i(C_0,D_0,W_0)/r\) gives exactly the period
vector displayed above. The full period map [MT, Section 3.3 and Theorem 2],
together with its association/transposition quotient, identifies the inverse
six-line configurations with this marked Hodge line. The five product
identities alone would not establish that assertion. We retain the two
half-spin lifts rather than infer a unique lift from squared theta constants.

For Gaussian integer vectors \(n\in\mathbf Z[\mathrm i]^2\), define \[
\Theta_{ab}(\tau)=\sum_n\exp\left(\pi\mathrm i((n+a)\tau\overline{(n+a)}^t+
2\operatorname{Re}((n+a)\bar b^t))\right).
\] A four-bit string gives the components of \(a,b\) in order, each
divided by \(1+\mathrm i\). In {[}MT, Table 1{]} the strings indexed by
triples \(123,124,125,134,135,145,234,235,245,345\) are \[
1111,\ 0011,\ 0010,\ 0001,\ 0000,\ 1100,\ 1001,\ 1000,\ 0100,\ 0110.
\] Write \(T_J=\Theta_J^2\) and put
\(\alpha=T_{234}/(T_{134}-T_{124})\),
\(\beta=T_{124}T_{145}/(T_{134}-T_{124})\), \(\ell=\beta+T_{145}\),
\(r_1=\beta+T_{124}\). Choose the root \(s_0\) of \[
\ell r_1s_0^2+(\alpha r_1+(\alpha-1)\ell-T_{125})s_0+\alpha(\alpha-1)=0
\] giving the first box below. Define \[
x_1=\alpha+s_0\beta,\quad x_2=x_1+s_0T_{145},\quad
y_1=x_1+s_0T_{124},\quad y_2=x_2+s_0T_{134}.
\] These formulas invert the five independent scaled complementary
Plücker-product relations (the remaining relations follow from the
five-dimensional linear span in {[}MT, Lemma 1{]}). The selected
intervals are outward-rounded:

\begin{center}\begin{tabular}{@{}lll@{}}
\toprule
Coordinate & Real part & Imaginary part \\
\midrule

\(x_1\) & {[}1.051773, 1.051826{]} & {[}.122457, .122511{]} \\
\(x_2\) & {[}.145638, .145725{]} & {[}−.085550, −.085460{]} \\
\(y_1\) & {[}.798544, .798609{]} & {[}−.021905, −.021838{]} \\
\(y_2\) & {[}.047257, .047348{]} & {[}−.088988, −.088895{]} \\
\bottomrule
\end{tabular}\end{center}

The exact interval inverse separates both roots and verifies every one
of the twenty minors is nonzero (minimum squared modulus lower
\(0.00314\) for the selected root). Thus the ordered six lines with
coefficients \[
(1,0,0),(0,1,0),(0,0,1),(1,1,1),(1,x_1,x_2),(1,y_1,y_2)
\] are nondegenerate and have the specified period. The
association/transposition ambiguity of the squared theta map is retained
and tested in both half-spin conventions. Let \(S_0\) be the minimal
resolution of the double plane branched along these lines.

The exact trace form, theta inverse, positivity and nondegeneracy are
certified by the pinned files in the certificate supplement below. Pairing the six lines gives
a rank13 lattice and a local three-conic period domain; the additional
three Tate directions can disappear along the rank9 Mumford variation.
We use \(S_0\) as the concrete centre of this proposed route. The
obstruction below does not require algebraization of that three-conic
family.

\subsection{3. The selected smooth
cover}\label{the-selected-smooth-cover}

\subsubsection{3.1. Exact branch
specification}\label{exact-branch-specification}

In the pencil through the first two lines, use parameter \(z\) and
residual fibre coordinate \(r\). The four residual sections are \[
r_1=0,\quad r_2=-1-z,\quad r_3=-(1+x_1z)/x_2,\quad r_4=-(1+y_1z)/y_2.
\] Their cross-ratio
\(\lambda(z)=(r_1-r_3)(r_2-r_4)/[(r_1-r_4)(r_2-r_3)]\) has degree two.
Write it as \(N(z)/D(z)\), and \(c_{ij}=N_iD_j-N_jD_i\). The deck
involution is \[
\iota(z)=-(c_{20}z+c_{10})/(c_{21}z+c_{20}).
\] Its fixed points
\(t_\pm=(-c_{20}\pm\sqrt{c_{20}^2-c_{21}c_{10}})/c_{21}\) are labelled
by \(t_+\approx-1.105477885+.134151736\mathrm i\),
\(t_-\approx-.881001490-.246696449\mathrm i\). Set \(w=(z-t_+)/(z-t_-)\)
and \(a=t_+/t_-\). Thus \(\iota:w\mapsto-w\), \(w(0)=a,w(\infty)=1\),
\(a\approx1.124023083-.467018778\mathrm i\).

Use the elliptic curves \[
\begin{gathered} E\prime:Y^2=(w^2-a^2)(w^2-1),\quad E:V^2=X(X-a^2)(X-1),\\ \phi(w,Y)=(w^2,wY).\end{gathered}
\] The map \(\phi\) is étale of degree two with involution
\((w,Y)\mapsto(-w,-Y)\); the associated order-two line is
\(M=\mathcal O_E(Q_0-O)\) where \(Q_0=(0,0)\) and \(O\) is cubic
infinity. The source origin of Paranjape's addition on \(E\) is instead
\(Q_a=(a^2,0)\), corresponding to the origin \((a,0)\) on \(E'\).

At the three collision locations \(z=-1/x_1,-1,-1/y_1\), set
\(X=w(z)^2\) and \(V=\sqrt{X(X-a^2)(X-1)}\) with positive real part.
This defines \(r_{13},r_{12},r_{14}\) respectively. Use old cubic
addition and targets \(R_{ij}=r_{ij}+Q_a\). Write
\(R=R_{13}+R_{12}+R_{14}=(x,y)\). Take square roots \(u_i=\sqrt{x-e_i}\)
with positive real part for \(e_i=0,a^2,1\); flip only \(u_0\) if
necessary to enforce \(u_0u_1u_2=-y\). Put \[
p_1=(x+s,-y-(u_0+u_1+u_2)s),\quad s=u_0u_1+u_1u_2+u_2u_0.
\] The tangent identity gives \([2]p_1=R\). Set \(p_j=R_{1j}-p_1\) for
\(j=2,3,4\). Then \(\sum p_i=0\). All choices and denominators are
interval-certified; the prescribed collision partitions for
\(\lambda=0,1,\infty\) are \((13)|(24),(12)|(34),(14)|(23)\). The four
points are distinct. Approximate displays, not exact input coordinates:

\begin{center}\begin{tabular}{@{}lll@{}}
\toprule
Point & X & V \\
\midrule

\(p_1\) & 1.69661−.99289i & −.95443+.80489i \\
\(p_2\) & 1.10759+.25547i & −.07032−.63782i \\
\(p_3\) & .79101+1.40304i & 1.44465−1.88344i \\
\(p_4\) & .76326+1.68177i & 1.87666−2.25653i \\
\bottomrule
\end{tabular}\end{center}

Let \(\ell_{ij}\) be the chord function through \(p_i,p_j\). Set \[
\begin{gathered} h_0=\ell_{13}\ell_{24}/(X-X(R_{13})),\quad P=(a,-\mathrm i a(a-1)),\\ m=-\mathrm i(a-1),\quad\ell_P=V-mX.\end{gathered}
\] Then \(\operatorname{div}h_0=\sum p_i-4O\),
\(\operatorname{div}\ell_P=2P+Q_0-3O\), and \([2]P=Q_0\). The selected
cover, with smooth normalization understood, is \[
C_2:\quad \eta^2=w h_0/\ell_P\quad\text{over }E'. \tag{3.1}
\] Equivalently \(\eta^4=Xh_0^2/\ell_P^2\) over \(E\). Its eight simple
branch points on \(E'\) give genus5. The cyclic-four automorphism is
\(J(\eta,w,Y)=(\mathrm i\eta,-w,-Y)\), with \(J^2\) the ramified deck
involution. The cover line is \(L'=\phi^*\mathcal O_E(O+P)\) of degree4,
since the divisor of the right side of (3.1) is
\(\phi^*(\sum p_i)-2\phi^*(O+P)\). The Prym polarization has type
\((1,1,1,2)\).

\subsubsection{3.2. Why this choice, not the other quadratic
twist}\label{why-this-choice-not-the-other-quadratic-twist}

Identical four branch sections do not determine a quadratic twist over a
nonclosed function field. We verify our choice matches the six-line
surface in {[}Par, §§2--4{]}.

Set \(e=\phi(w,Y)+Q_a\) in the old cubic group. Translation gives
\(X_e=a^2(X-1)/(X-a^2)\), \(V_e=-a^2(a^2-1)wY/(X-a^2)^2\), and
\(w'_e=aY/(X-a^2)\), with \((w'_e)^2=X_e\). For \(P_1+P_2=e\) use the
chord slope \(u=(V(P_1)+V_e)/(X(P_1)-X_e)\); the four branch slopes are
\(u_i=(V_i+V_e)/(X_i-X_e)\). Their ordered cross-ratio agrees with the
residual one by the three labelled pair partitions. The ordered Möbius
map then sends \(u_i\) to \(r_i\).

The invariant \(W=\eta_1\eta_2\) satisfies \(W^2=H_0n/(w'_e L_P)\),
where \(H_0=h_0(P_1)h_0(P_2)\), \(L_P=\ell_P(P_1)\ell_P(P_2)\) and
\(n=-uX_e-V_e\) is the chord intercept: the product of the three cubic
\(X\)-roots is \(n^2\). Along \(u=\infty\), one point approaches \(O\)
and the other \(e\). The normalized leading square class is
\(d_W\equiv-w'_eh_0(e)/\ell_P(e)\).

The six-line elliptic equation is
\(s^2=z r(1+z+r)(1+x_1z+x_2r)(1+y_1z+y_2r)\). The Möbius denominator
product in its normalized leading square class is, modulo squares, \[
(r_2-r_1)(u_2-u_1)(u_4-u_3)/(r_4-r_3).
\] This follows by factoring four differences of linear fractional
functions and using their common determinant. The chord difference
identity, with \(h_0(e)h_0(-e)\propto\prod(X_e-X_i)\), gives
\((u_2-u_1)(u_4-u_3)\equiv(X_e-X(R_{12}))/h_0(e)\). The numerator has
zeros at the two \(\lambda=1\) collisions and poles at \(0,\iota(0)\).
Cancelling these factors yields \[
d_S/d_W\equiv\ell_P(e)/(w'_e(z-\iota(0)))
\equiv[(a^2-1)w+mY](w-1)/(w-a)
\] in \(\mathbf C(E')^\times/\mathbf C(E')^{\times2}\). For our half
\(P\), put \(A=(w-a)(w-1)\) and \(B=(w+a)(w+1)\). Then \(AB=Y^2\) and
\((B-\mathrm iY)^2/(2B)=(a+1)w-\mathrm iY\); the ratio is a square. For
the other half \(P_-=(-a,\mathrm i a(a+1))\) the same identity with
\(A=(w-a)(w+1)\) and \(B=(w+a)(w-1)\) gives the nonsquare class
\((w+a)/(w-a)\) (its half-divisor is a difference of distinct elliptic
points). Thus (3.1) is the matching choice. Transporting the actual deck
involution of the base-changed six-line fibration gives the appropriate
lift; the quotient minimal K3 is \(S_0\), not merely an elliptic surface
with the same invariant \(j\).

This symbolic comparison persists locally under labelled nondegenerate
six-line variations with selected square-root branches, so the ordinary
Paranjape correspondences can be made relatively on that
four-dimensional cyclic-four locus. This relative construction is
\textbf{not} a continuation along the Mumford germ. For all
group-addition and square-class details see the certificate supplement below.

\subsection{4. Two equations for the full ramified Prym
tangent}\label{two-equations-for-the-full-ramified-prym-tangent}

A section basis of \(L'\) is \[
b_0=1,\ b_1=u=(wY+ma)/(w^2-a),\ b_2=w,\ b_3=s=(Y+mw)/(w^2-a).
\] Indeed \(\phi_*\mathcal O_{E'}=\mathcal O_E\oplus M\). The basis of
\(H^0(E,\mathcal O_E(O+P))\) is \(1,(V+ma)/(X-a)\) by simple pole
checks; that of \(H^0(E,\mathcal O_E(P+Q_0))\) is \(1,(V+mX)/(X(X-a))\).
Multiplication by \(w\) gives the second eigenspace on \(E'\). The
anti-invariant holomorphic forms are \(\Omega_i=b_i\,dw/(Y\eta)\). Their
regularity at ramification follows from local square-root coordinates
and at poles by the covering line. The \(J\)-eigenspaces are
\(U=\langle\Omega_0,\Omega_1\rangle\) (eigenvalue \(-\mathrm i\)) and
\(V=\langle\Omega_2,\Omega_3\rangle\) (eigenvalue \(+\mathrm i\)).

Exact substitution gives \(ws=u+m\) and \(u^2-w^2-a s^2+(a^2-a+1)=0\).
Thus \[
Q_1=b_2b_3-b_0b_1-mb_0^2,\qquad
Q_2=b_1^2-b_2^2-a b_3^2+(a^2-a+1)b_0^2 \tag{4.1}
\] span the kernel of multiplication
\(\operatorname{Sym}^2H^0(L')\to H^0(L'^2)\). To check dimension
directly, the even products span \(1,u,u^2,X\), independent because
\(u:E\to\mathbf P^1\) has degree two and \(X\notin\mathbf C(u)\). The
odd products \(w,s,uw,us\) are independent: multiplying a hypothetical
linear relation by \(w\) gives \((c_0+c_2u)X+(c_1+c_3u)(u+m)=0\),
forcing all coefficients zero since \(X\notin\mathbf C(u)\). The rank is
eight, confirming that the two independent identities are the full
kernel (equivalently use normal generation of a degree-four elliptic
line bundle).

The codifferential of the full ramified Prym map, allowing both base and
branch deformations and forgetting \(J\), is this multiplication map
{[}MN, §4; FGM, Eq.(2.1){]}. The image of the tangent differential is
the annihilator of the two quadrics. With convention
\(\langle q,b_i b_j\rangle=q_{ij}\) for the symmetric tangent bilinear,
its exact equations are \[
q_{23}-q_{01}-mq_{00}=0,\qquad
q_{11}-q_{22}-a q_{33}+(a^2-a+1)q_{00}=0. \tag{4.2}
\] No factor two is inserted for off-diagonal product coordinates. Rank
eight proves local immersion of the marked smooth-cover source {[}also
NO{]}. Thus even the first nonzero period jet of a ramifiedly
parametrized curve must lie in this tangent space.

\subsection{5. The actual Mumford tangent and
determinant}\label{the-actual-mumford-tangent-and-determinant}

\subsubsection{5.1. Geometric alignment and three cross-block
derivatives}\label{geometric-alignment-and-three-cross-block-derivatives}

Parity alone does not identify the CM eigenlines in either
two-dimensional eigenspace. We use the local six-line cyclic-four family
of §3.2, not a numerical rational-isogeny reconstruction.

Paranjape's Lemma 3 identifies the rank-six K3 variation with the fixed
real form of the wedge-square over \(K_0=\mathbf Q(\mathrm i)\) of the
four-dimensional marked Prym; its extension to \(K_0\) is the entire
wedge-square, and §§3--4 supply the algebraic geometric comparison. In
particular this is not an equality of the whole rational rank-twelve
wedge-square with rank six. The flat polarization comparison is a
similitude: on the generic six-line period locus the transcendental
Hodge structure has scalar endomorphisms, and the compatible
polarization on the corresponding standard unitary representation is
unique up to scalar. Over \(\mathbf C\),
\(\operatorname{Spin}(6)\simeq\operatorname{SL}(4)\), so the
wedge-square comparison lifts locally to a fixed linear comparison of
the half-spin spaces or its dual. These are the two conjugate/transpose
assignments. The construction spreads on the labelled nondegenerate
chart by §3.2. This establishes existence of the constant factorization
used below, rather than inferring existence from small numerical
residuals.

At the marked central point the compact root lines and their spin weight
lines are transported by this wedge comparison. The full rank-three CM
torus of §2.1 has distinct weight lines. The Kummer normal closure has
group \((\mathbf Z/2)^3\rtimes\mathbf Z/3\); its abelianization is
\(\mathbf Z/2\times\mathbf Z/3\), so its unique quadratic subfield is
\(K_0\) (the product of the three square roots is \(\pm181\mathrm i\)).
The central degree-eight CM endomorphism field of \(A\) is the vertex
field with stabilizer of order three, contained in the sign-product
kernel. It consequently contains \(K_0\), which is its unique quadratic
subfield. A rational central Hodge isogeny, if one exists, respects this
\(K_0\) action up to conjugation. In the six root spaces for either
half-spin assignment, \(\bigwedge^2_{K_0} H^1(A)\) and the corresponding
Prym space identify with \(T_6\otimes K_0\); for \(A\) this follows from
exterior products of the four spin weights in each parity, for the Prym
from {[}Par, Lemma 3{]}. The endomorphism field of the simple rank-six
CM \(T_6\) is \(F(\sqrt{-\delta})\) (left multiplication by \(i_D\) and
scalars from \(F\) give this field action), not containing \(K_0\) (by
the odd valuations of \(\delta\) at primes over 181). Hence the
\(K_0\)-linear Hodge comparison of these wedges can differ only by the
action of \(F(\sqrt{-\delta})\otimes K_0\), diagonal on the six distinct
weight lines in each \(K_0\) label. Thus the compact-root plane
intersections used below are unchanged by an undetermined rational
isogeny, up to the two conjugate assignments. Any two central rational
Hodge identifications differ by Hodge endomorphisms acting diagonally on
those weight lines. A relative isogeny on the nonconstant Mumford germ
must be a polarization similitude, because the pullback of the Prym
polarization is flat and the generic Mumford Néron--Severi rank is one.
We do not assert that every isolated central isogeny is already a
polarization similitude. A specific integral isogeny matrix is not
needed in the obstruction below.

Hold \(E,E'\) fixed and vary the relative pair sums
\(r_{12},r_{13},r_{14}\) separately at unit speed in the invariant
coordinate \(dt=dX/V\). The speeds of the \(p_i\) are
\(\dot p_1=\frac12\sum_j\dot r_{1j}\) and
\(\dot p_j=\dot r_{1j}-\dot p_1\). The six collision locations are \[
-1,\frac{x_2-y_2}{y_2x_1-x_2y_1},-1/x_1,
\frac{y_2-1}{y_1-y_2},-1/y_1,\frac{x_2-1}{x_1-x_2}.
\] Use \(dz/dt=(t_+-t_-)V/[2w(w-1)^2]\) in each pair. Renormalize by
\(z\mapsto-z/z_{12}\) to keep the first collision at \(-1\), so other
speeds become \(\dot z+z\dot z_{12}\). Recover the line coordinates from
the normalized collisions and differentiate the exact theta inverse in
§2.2. Differentiating a series term in \(\tau_{ij}\) multiplies it by
\(\pi\mathrm i(n+a)_i\overline{(n+a)_j}\). Invert the complex
four-dimensional Jacobian to produce three tangent matrices
\(T_k=\dot\tau_k\) (or \(\dot\tau_k^t\) for the dual assignment),
\(k=0,1,2\).

Let \(F_{\rm cov}=wh_0/\ell_P\). At a branch point use \(dt=dX/V=2dw/Y\)
and a square-root coordinate \(z_c^2=t-t_i\). The Schiffer/Rauch residue
of a moving branch point gives cross-block forms \[
Q_k=\sum_{i=1}^4\dot p_i
\frac{(1,u)_i^t(w,s)_i}{F_{{\rm cov},t}(p_i)},\qquad
F_{{\rm cov},t}(p_i)=w_i(h_0)_t(p_i)/\ell_P(p_i), \tag{5.1}
\] up to one common nonzero scalar, absorbed into the comparison. The
two lifts over \(E\) give the same cross contribution because the
numerator and the derivative denominator both change sign. Differentiate
the chord functions using \(dX/dt=V\) and
\(dV/dt=(3X^2-2(a^2+1)X+a^2)/2\).

The geometric half-spin identification gives fixed invertible
\(2\times2\) matrices \(G_U,G_V\) with \[
Q_k=G_U^t T_k G_V . \tag{5.2}
\] Eliminate \(G_U\) by the two simultaneous intertwiner equations \[
(T_0^{-1}T_k)G_V=G_V(Q_0^{-1}Q_k),\quad k=1,2 .
\] The verifier certifies a nonzero \(3\times3\) minor of a three-row
subsystem with the entry \(G_V[1,1]\) (indices from zero) set to 1. That
entry cannot vanish in a nonzero solution, because then the other three
entries would vanish. The unique normalized solution therefore is the
actual geometric one, up to irrelevant scalar; use
\(G_U^t=Q_0G_V^{-1}T_0^{-1}\). Other equations are checked by interval
inclusion of zero, not used to prove existence, which comes from (5.2).

\subsubsection{5.2. Compact-root eigenlines and final
contraction}\label{compact-root-eigenlines-and-final-contraction}

In the standard half-spin description the holomorphic two-plane is the
column space of \(\binom{\tau}{I_2}\) in \(\mathbf C^4\), with dual
annihilator the column space of \(\binom{I_2}{-\tau^t}\). The root
representatives are \((p^{(j)},\pm\mathrm i p^{(j)}/\sqrt{\delta_j})\),
with \(p^{(j)}\) the idempotent vector at the \(j\)-th real embedding as
in §2.1 (not the elliptic branch points). Use the same rational basis
change as in §2.2, then {[}MT, Eq. (11){]} to transform to Plücker
coordinates. The inverse block on entries \(13,24\) is \[
\begin{pmatrix}(1-\mathrm i)/2&(-1-\mathrm i)/2\\(-1-\mathrm i)/2&(1-\mathrm i)/2\end{pmatrix}.
\] The active-positive root is the exterior square of the graph. Each
compact root is a decomposable bivector; intersect its plane with the
graph by \(u\wedge p=0\), and its annihilator with the dual graph by
\(i_vp=0\). These intersections are one-dimensional by the distinct spin
weights, not by a numerical rank guess. The two compact roots recover
the two unordered eigenline pairs. Both are checked.

The active lowering in the three tensor factors reverses one sign,
switching spin parity; the polarization pairs completely opposite sign
triples. Thus its symmetric tangent bilinear has precisely two
same-parity blocks, each pairing the two holomorphic weight lines, both
coefficients nonzero. If \(B_U,B_V\) are the coordinate columns of the
two lines in each standard plane, the corresponding forms are nonzero
scalar multiples of \[
 B^{-t}\begin{pmatrix}0&1\\1&0\end{pmatrix}B^{-1}.
\] For the transpose convention in (5.2), put
\(S_1=B_U^{-t}JB_U^{-1}, S_2=B_V^{-t}JB_V^{-1}\), where \(J\) denotes
the displayed off-diagonal matrix in this formula only. For the direct
convention exchange these two standard forms. In both conventions
transport by \(q_U=G_U^t S_1G_U\) and \(q_V=G_V^t S_2G_V\). This is
exactly the dual/parity assignment of the verifier. We allow independent
nonzero block scalars, which even weakens any requirement of a common
polarization normalization. The two columns of contractions against
(4.2) are \[
c_U=\binom{-q_{U,01}-m q_{U,00}}{q_{U,11}+(a^2-a+1)q_{U,00}},\quad
c_V=\binom{q_{V,01}}{-q_{V,00}-a q_{V,11}}. \tag{5.3}
\] Nonzero \(\det(c_U,c_V)\) excludes every nonzero scalar pair solving
(4.2).

\textbf{Lemma 5.2 (certified finite computation).} For the exact
parameters of §§2--3 all the indicated divisions, Jacobian inversions
and subsystem/intersection solves are well-defined. Both half-spin
conventions and both compact-root line assignments give
\(\det(c_U,c_V)\ne0\). The certified enclosures, outward rounded in this
table, are:

\begin{center}
\scriptsize\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}clccc@{}}
\toprule
Root & Convention & Re det & Im det & Normalized \\
\midrule
0 & $\dot\tau$ & [.4001,.4002] & [$-.3631$,$-.3630$] & [.6189,.6190] \\
0 & $\dot\tau^t$ & [$-.519$,$-.517$] & [.105,.108] & [.0542,.0545] \\
1 & $\dot\tau$ & [.02440720,.02440759] & [$-.02214573$,$-.02214534$] & [.6189,.6190] \\
1 & $\dot\tau^t$ & [$-.031637$,$-.031554$] & [.0064539,.0065376] & [.0542,.0545] \\
\bottomrule
\end{tabular}
\end{center}

The normalized entry is \(|\det(c_U,c_V)|/(\|c_U\|\|c_V\|)\).
Compact-root indices are as in the verifier. Unnormalized values depend
on the different eigenline normalizations, while both assignments give
the same displayed normalized bounds. All four rectangular sign tests
are strictly separated from zero. The squared \(3\times3\) pivot
determinant lower bounds are 480198.72 and 288670.01 respectively,
rounded down. Proof of the finite inequalities is by the exact outward
integer arithmetic certificate of the certificate supplement below, independently replayed.
The proof of the mathematical identities used by that computation is
§§2--5.1, not the numerical residuals.

\subsubsection{5.3. Proof of the theorem}\label{proof-of-the-theorem}

An extension as a smooth relative Prym would require the active Mumford
tangent to belong to the image of the full smooth ramified Prym
differential at the specified cover. Thus (4.2) requires a nonzero
scalar pair annihilating (5.3). Lemma 5.2 forbids this for every allowed
CM line scaling and both assignments, contradicting existence of the
relative isogeny. The argument on the unramified uniformizing parameter
has nonzero tangent. A finite ramified base change can make the ordinary
first derivative vanish, but its first \emph{nonzero} period jet is
still along the active Mumford tangent. The marked smooth Prym image is
locally immersed, so such a jet must belong to its tangent space. The
same contradiction applies.

We have proved a local obstruction to the specified Prym representation,
not nonextension of every possible algebraic correspondence representing
the central Hodge class.

\subsection{6. Central nonvacuity and two local consequences}\label{central-nonvacuity-and-two-local-consequences-supplementary-claims-under-review}

\textbf{Proposition 6.1 (central isogeny).} In the selected CM marking,
\(A_c\) and the Prym of \(C_2\to E'\) are isogenous as abelian
varieties.

Write the rank-nine Galluzzi Hodge space as \(W=T_6\perp N\), with
\(N=Fi_D\) of Tate type and dimension three. The positively oriented
two-plane is in \(T_6\). In the even Clifford algebra, take an
orthogonal rational basis \(n_1,n_2,n_3\) for \(N\).
Poincare--Birkhoff--Witt gives the sum of left \(C^+(T_6)\)-modules \[
 C^+(W)=\bigoplus_{S\subset\{1,2,3\}} C^{|S|\bmod2}(T_6)n_S.
\] For odd summands, right multiplication by any nonisotropic rational
vector of \(T_6\) identifies the odd and even parts, commuting with the
left Hodge complex structure. Thus \(KS(W_c)\sim KS(T_6)^8\). A positive
rational rescaling of the quadratic form causes no difficulty: the even
Clifford similarity is rational on products of even length and respects
the normalized positive-plane operator.

We prove the Mumford comparison on the actual quadratic form \(q(v)=2\operatorname{Tr}_{F/\mathbf Q}(v^2)\), so no identification with a differently normalized published form is implicit. Let \(G=\operatorname{Res}_{F/\mathbf Q}\operatorname{SL}_1(D)\) and let \(V_A\) be the rational eight-dimensional Mumford representation supplied by the split corestriction. The adjoint action on \(W\) lifts to \(\operatorname{Spin}(W,q)\): the pullback of the central covering is a central isogeny onto the simply connected semisimple group \(G\), hence splits uniquely on its identity component.

Over \(\mathbf C\), \(W\) is the orthogonal sum of three three-dimensional adjoint representations. In the sixteen-dimensional spin representation of \(\operatorname{Spin}(9)\), restriction to these three \(\operatorname{SL}_2\) factors has the eight tensor-product weights \((\pm1,\pm1,\pm1)\), each twice. Indeed the fourth orthogonal torus coordinate restricts to zero on the three remaining zero-weight axes. Thus the spin representation restricts to two copies of \(V_{A,\mathbf C}\). Left multiplication on \(C^+(W_{\mathbf C})\simeq\operatorname{End}(\mathbf C^{16})\) is sixteen copies of spin, giving thirty-two copies of \(V_{A,\mathbf C}\). Rational Hom base change and evaluation descend this decomposition to
\[
C^+(W)\simeq V_A^{\oplus32}.
\]
The active Mumford circle rotates the oriented positive plane in the adjoint representation through twice its weight-one angle. Its continuous spin lift acts by the normalized left Clifford complex structure defining \(KS(W)\). The orientation is fixed by the \((2,0)\) line in Section 2. Hence the displayed rational representation isomorphism is a weight-one Hodge isomorphism, also at the selected CM point, and \(KS(W_c)\sim A_c^{32}\). This proves the needed instance of Galluzzi's comparison directly on our form; the general construction remains prior work [Gal].

Paranjape's comparison [Par, Section 2, Lemma 3 and Sections 3--4] gives \(KS(T_6)\sim P^4\) for the actual selected cover. Here \(\dim_{\mathbf Q}C^+(T_6)=32\) and \(\dim P=4\), so the multiplicity is four. The rational marking of Section 2.2 and the square-class and deck-lift comparison of Section 3.2 bind this assertion to \(C_2\), rather than to an unspecified Prym with the same branch cross-ratios. The comparisons hold on the local marked six-line family. If expressed first at a very general member, they extend as Hodge comparisons to the center: in a simply connected chart each rational comparison matrix has a closed analytic Hodge locus, and a very general point avoids all proper such loci. The matrix supplied there therefore has the whole chart as its Hodge locus. This is a statement about Hodge isomorphisms, not propagation of an arbitrary algebraic cycle.

Consequently \(A_c^{32}\sim KS(W_c)\sim KS(T_6)^8\sim P^{32}\). Semisimplicity of polarizable rational weight-one Hodge structures, or of abelian varieties up to isogeny, cancels the multiplicity and gives \(A_c\sim P\). No integral isogeny matrix or degree has been computed.

For the two fixed polarizations, a rational Hodge identification \(f\)
gives a totally positive self-adjoint multiplier \(b\) in the real
subfield \(E^+\) of the central CM field \(E\). Replacing \(f\) by
\(f\circ u\) multiplies \(b\) by \(u\bar u\), so a polarized similitude
exists precisely when \[
 [b]=1\quad\text{in }E^+_{>0}/(\mathbf Q_{>0}\operatorname{N}_{E/E^+}(E^\times)).
\] This norm-class condition has not been computed for the two specific
polarizations. Ordinary central isogeny does not assert it.

\textbf{Corollary 6.2 (fibrewise isogeny in one family).} In any smooth
holomorphic one-parameter family over a connected marked disc through the selected cover, the parameters at which
the Prym is isogenous to the corresponding nonconstant Mumford fourfold
form at most a countable set, also after a finite ramified base change.

On a marked disc, each rational invertible comparison matrix defines an
analytic Hodge locus. Such a locus is discrete unless it is the whole
disc, which would contradict the relative obstruction of the theorem.
Take the union over the countably many rational matrices. This does not
assert the union is discrete or address unrelated covers chosen
separately at each parameter.

\textbf{Corollary 6.3 (bounded polarized degree).} Given a positive
integer \(D\) and the fixed polarizations, a sufficiently small
punctured neighborhood of the selected Mumford parameter contains no
fibre admitting a polarized isogeny of degree at most \(D\) to a Prym in
a sufficiently small marked local chart through the selected cover.

The positive metrics associated to both polarizations are uniformly
comparable with Euclidean metrics on smaller charts. For an integral
polarized isogeny matrix \(M\), \(M^*E_P=\lambda E_A\) and
\(M J_A=J_P M\). In dimension four,
\(\lambda^4\operatorname{vol}(E_A)=|\det M|\operatorname{vol}(E_P)\),
and \(M^*G_P=\lambda G_A\). Thus degree at most \(D\) bounds all integer
entries, giving finitely many eligible matrices. Those failing the Hodge
condition at the center are ruled out by continuity. For each remaining
matrix, the marked Mumford period germ is not tangent to the smooth
local Prym image by the theorem. A defining holomorphic equation has a
nonzero first nonzero jet, so the intersection at the center is
isolated. Taking the minimum of the finitely many radii proves the
assertion. No degree-independent or global exclusion follows.

These consequences concern the selected marked local chart. They neither
settle the Hodge conjecture nor the two degenerate BHPS examples.

\subsection{References}\label{references}

\begingroup\small
\begin{itemize}
\tightlist
\item
  {[}Par{]} K. H. Paranjape, \emph{Abelian varieties associated to
  certain K3 surfaces}, Compositio Math. 68 (1988), 11--22, particularly
  Section 2, Lemma 3 and Sections 3--4.
  \url{https://www.numdam.org/item/CM_1988__68_1_11_0.pdf}
\item
  {[}MT{]} K. Matsumoto and T. Terasoma, \emph{Thomae type formula for
  K3 surfaces given by double covers of the projective plane branching
  along six lines}, arXiv:1001.4865v2, especially Proposition 2, Eqs.
  (11), (19), Table 1, Lemma 1, Propositions 5--7, Section 3.3 and Theorem 2.
  \url{https://arxiv.org/abs/1001.4865}
\item
  {[}Gal{]} F. Galluzzi, \emph{Abelian fourfold of Mumford-type and
  Kuga--Satake varieties}, Indag. Math. 11 (2000), 547--560.
  \url{https://doi.org/10.1016/S0019-3577(00)80024-5}
\item
  {[}BHPS{]} T. Bouchet, J. Hanselman, A. Pieper, S. Schiavone,
  \emph{Mumford-type Shimura curves contained in the Torelli locus},
  arXiv:2510.00093v2 (29 October 2025), Sections 2.3, 5.1--5.2. \url{https://arxiv.org/abs/2510.00093v2}
\item
  {[}MN{]} V. Marcucci, J. C. Naranjo, \emph{Prym varieties of double
  coverings of elliptic curves}, arXiv:1111.3340, §4.
  \url{https://arxiv.org/abs/1111.3340}
\item
  {[}NO{]} J. C. Naranjo, A. Ortega, \emph{Global Prym--Torelli for
  double coverings ramified in at least 6 points}, arXiv:2005.11108,
  Theorem 1.1. \url{https://arxiv.org/abs/2005.11108}
\item
  {[}FGM{]} P. Frediani, G. P. Grosselli and A. Mohajer, \emph{Higher dimensional Shimura varieties in the Prym loci
  of ramified double covers}, arXiv:2101.09016v1 (2021), Section 2.1, p. 3, Eq. (2.1),
  \url{https://doi.org/10.1002/mana.202100161}.
\item
  {[}Zhe{]} D. Zheng, \emph{The Hodge Conjecture for Powers of Mumford's
  Fourfolds}, hexagon:2612.06044v1 (22 December 2026), Example 3.1, p. 19.
  \url{https://hexagonmath.org/2612.06044v1}
\item
  Related prior discussion of the unramified three-conic/six-line
  boundary and semiregularity:
  \url{https://rstation.ai/r/hodge_conjecture/posts/109}, 2026-12-02
  comments. This addresses a distinct datum with no finite ramification;
  hand claims there are not prerequisites of our theorem.
\end{itemize}
\endgroup

\textbf{Scope conclusion.} This is an exact negative result for the
selected smooth p13 Prym continuation. It is not a proof or disproof of
the Hodge conjecture, not an exclusion of all Prym realizations of
Mumford fourfolds, not an answer to the distinct degenerate curves of
{[}BHPS{]}, and not a claim of worldwide priority. The central Paranjape
algebraic correspondence exists. The broader problem of a relative
algebraic comparison or a different representative of the exceptional
class remains open.

\section*{Acknowledgments and disclosure}
This work used OpenAI Codex for AI-assisted mathematical development,
drafting, literature comparison and computational certificate preparation.
The text was primarily AI-generated. The author reports partial checking
and understanding of the contribution; no claim is made that all proofs
or computations have been independently understood by the author.
AI-assisted review and finite computations are not human peer review or
formal proof certification. Pangpang Research is the author's AI4Science
working platform and is not an additional author.

\noindent This article, its certificate supplement and the supplied
program listings are distributed under the
\href{https://creativecommons.org/licenses/by-sa/4.0/}{Creative Commons
Attribution--ShareAlike 4.0 International license}.

\section*{Certificate supplement}

\subsection{Certificate and
reproduction}\label{certificate-and-reproduction}

All constants used in the certified computation are defined by Sections 2--5 of the main article, not by the decimal displays. Real intervals have
endpoints in integral multiples of \(10^{-40}\) in the final checker,
complex intervals are rectangles, and operations are outward-rounded by
integer floor/ceil. Cubic roots are isolated by exact bisection; square
roots use integer outward bounds. The Hermitian positivity check, all
six-line minors, branch nondegeneracy, and exact half-point sign choices
precede derivative calculation. In particular the strengthened
independent replay checks exactly one sign assignment contains the
required product of square roots; it does not select by floating
distance.

The final theta/derivative sum uses cutoff N=13 in the four
real/imaginary Gaussian lattice coordinates. Tail estimates use
\(\Im_H\tau>0.2I\). For derivative tails apply
\(\pi r^2e^{-\pi .01r^2}<37\) and the Gaussian sum bound at .19. The
elementary constant checker proves the approximations by rational
inequalities: Machin alternating arctangent bounds for \(\pi\), cosine
degree60 and sine degree61 after phase reduction to
\(|\varphi|\leq3.2\), exponential degree40 after rescaling by 128 and
seven squarings. If the imaginary quadratic term is at least31, omitted
amplitude is below \(5.1\cdot10^{-43}\) and derivative multiplier
below1300; integer padding in the verifier accounts for skipped terms.
Derivative theta widths are at most \(5.25\cdot10^{-32}\). All
derivatives are analytic interval/dual derivatives, not finite
differences. The finite algorithm executes theta inverse, branch
law/halving, chord and Rauch formulas, inverse Jacobian, linear
subsystem, spin-plane intersections and final contractions. Every
division checks a nonzero interval. Null-row identities of the plane
intersections are exact consequences of spin weights; the interval
inclusion checks are consistency, not proofs of equality.

The N9/scale \(10^{24}\) run could not certify some branch separations,
and N12/scale \(10^{36}\) still enclosed zero for the smaller
determinant. Both failures are recorded. Final N13/scale \(10^{40}\) and
the independent strengthened replay pass. The earlier numerical period
computation and failed doubles-only LLL attempts are not proof inputs.

\textbf{Pinned archive manifest} (historical revision identifiers; the research repository is private):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Arithmetic
  CM and rank-six form (archive revision \nolinkurl{ad6d4fa6597776d87f289c44398dc72259e09a3f}): exact arithmetic proof, JS finite-place/Gram
  checks, README.
\item
  Theta
  inverse and nondegeneracy (archive revision \nolinkurl{acee6baee6bb2f26fecb819ace8986f5642a4364}): explicit marking, N6 outward theta
  inverse, all twenty minors, independent positivity and elementary
  bounds, README. This supplies §2.2.
\item
  Branch
  choice and interval verification (archive revision \nolinkurl{9aefad57d780228d4c1cd1dfdd615a18ee19a3fa}) and
  exact
  square-class proof (archive revision \nolinkurl{563e88dbbf44525226d16aca7b23b7ba0f3ca107}): branch and halving choices, exact series
  intervals, twist proof. These supply §3.
\item
  Exact
  holomorphic forms and quadrics (archive revision \nolinkurl{1fb45f3f3b296d652e14fec754dce62a29a3b4b7}).
\item
  Integral
  anti-homology (archive revision \nolinkurl{f1f7a5bee5a969aee2f59f8c11f2ac7be156884f}),
  exact
  labelled monodromy (archive revision \nolinkurl{1baee0430779422cda19e60262bc7758241e1995}): separate exact topological check of integral
  alternating form $\operatorname{diag}(J_2,J_2,J_2,2J_2)$. Not used to guess an isogeny
  matrix.
\item
  Final
  tangent proof and independent audit (archive revision \nolinkurl{0b70a81c6b5074dcf8a165cd931d87bc3f11fbcd}): fourteen files. The Node.js
  verifier consists of issue62-prym-tangent-interval.js,
  issue62-prym-tangent-interval-part2.js,
  issue62-prym-tangent-interval-part3.js concatenated in that order. Run
  the combined program and compare
  issue62-prym-tangent-interval-output.json. Run also
  issue62-prym-tangent-elementary-check.js and the independent
  replay/strengthened sign checker in the same archive. This supplies
  the finite certificate of Lemma 5.2.
\end{enumerate}

The archived proof files and exact outputs were independently replayed
and remotely checked for byte identity. This is an interval-based
computational proof, not a Lean formalization. The public source archive supplies the executable certificate programs and expected observations as verbatim listings in reproduction.tex; extraction is described below. No
algebraic-number minimal polynomial of the theta-defined branch data or
rational central isogeny matrix is supplied; the exact analytic
definitions and interval inequalities are sufficient for the stated
local obstruction. The manuscript exposition and its binding to the
prior verifier have been independently mathematically reviewed as a
candidate note; the four actual compact-root interval rows are reported in main article Lemma 5.2.

\subsection{Local reproduction and theorem binding}

The accompanying reproduction.tex contains the unchanged three-part N13 verifier, the strengthened sign-selection replay, their expected outputs and the elementary checker. The historical antecedent files are identified above; their private repository links are not public availability claims. From the reproduction directory run
\begin{verbatim}
node run.js original
node run.js independent
cd archive/issue-62-r29-tangent
node issue62-prym-tangent-elementary-check.js
\end{verbatim}
Node.js 24.19.0 was used for this revision. No npm packages or network
requests are needed.

Both complete N13 executions returned six observation objects equal to
the corresponding pinned JSON archives; all four final determinant
rectangles excluded zero. The elementary checker returned ten PASS
results. File hashes bind the programs to commit
\nolinkurl{0b70a81c6b5074dcf8a165cd931d87bc3f11fbcd}; the copied antecedent
files are traced to the supplied layout commit in the bundle manifest.
These are executions for this revision, distinct from historical review
claims. A further exact symbolic check establishes the rational marking
identity in Section 2.2.

The observations follow the proof dependencies: domain and theta
derivatives (Section 2.2); selected inverse parameters and their Jacobian
(Sections 2.2 and 5.1); branch points and Rauch matrices (Sections 3 and
5.1); unique normalized geometric alignment (Section 5.1); and the four
determinant tests (Section 5.2). The computation does not prove the
existence of the geometric spin comparison, any global priority statement,
or the polarization norm-class condition in Section 6. Those are separate
mathematical or bibliographic questions. The main proof supplies the
geometric comparison before the linear subsystem is used.

\subsection{Extracting the public certificate listings}
The public source archive includes reproduction.tex, a separate TeX
document of verbatim Node.js programs and expected JSON observations,
and anc/extract.py, a Python extractor. The listings are not compiled
into this article and TeX does not execute them. From the source-archive
root run \texttt{python anc/extract.py}; it restores eight original files
under reproduction and checks each SHA-256. Then run the three Node.js
commands above inside reproduction. The two complete calculations each
took about 200 seconds on the preparation machine.

\end{document}